\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\title{Simplex coverings and sharper lower bounds\\for asymptotic Wilf density}
\author{Jason Collier}
\date{22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For numerical semigroups of fixed embedding dimension $e$, we study the lower
limit of the proportion of integers below the conductor that belong to the
semigroup as the multiplicity tends to infinity. We improve the lower bound
in Svoray's Theorem C for every $e\ge4$. The new bounds exceed $0.2566292$
for $e=4$ and $0.2019527$ for $e=5$. We combine a simplex covering estimate
with an integral bound for remainders on arithmetic progressions.
The finite form implies that any counterexample to Wilf's conjecture with
five minimal generators has multiplicity at most $387\,278\,970$.
\end{abstract}

\section{The density problem}
Let $S\subseteq\N=\{0,1,\ldots\}$ be a cofinite additive submonoid with
minimal generators $m<g_1<\cdots<g_d$. Write $e=d+1$, $F=\max(\N\setminus S)$,
$c=F+1$, $L=|S\cap[0,c)|$ and $W=eL-c$. Wilf's conjecture asks whether
$W\ge0$. Zhai \cite[Question 1]{Z} asks for
\[
 \alpha_e=\liminf_{\substack{m\to\infty\\ e(S)=e}}L/c
\]
and in particular whether $\alpha_e=1/e$.
Svoray \cite[Theorem C]{S} and Tanaka \cite[Theorem 1.1]{T} both
establish strictness for $e\ge3$. Svoray determines $\alpha_3=\sqrt2-1$.
We take $d\ge3$ throughout.

Put $h=(d-1)/2$, $a=2(\sqrt2-1)$ and
\[
 f_d(q)=\frac{q(1-q^{1/d})}{1-q},\quad
 q_d=\begin{cases}7/25&d=3,\\79/343&d=4,\\1/16&d\ge5,\end{cases}
 \qquad k=f_d(q_d),\quad b=h-k .
\]
Here $0<k<1/d$ since $f_d(q)=1/\sum_{j=1}^d q^{-j/d}$.
\begin{theorem}\label{main}
Let $y$ be the unique positive solution of
\begin{equation}\label{root}
 y+\frac{be}{a}\frac{y}{1+y}=k .
\end{equation}
Then $\alpha_e\ge(1+y)/e$. More generally one may increase $q_d$
to $1-1/\theta$ whenever $\theta$ is a stronger lower bound for the
lattice covering density of a $d$-simplex.
\end{theorem}
The left side of \eqref{root} increases from zero to infinity, so $0<y<k$.
For comparison, put $k_0=f_d(1/16)$. Svoray's displayed lower bound is
$(1+k_0/(3d^2-2))/e$. Our gain follows from
\[
 y>\frac{k}{1+be/a}>\frac{k_0}{3d^2-2},
\]
since $a>1/2$ and $1+2he=d^2$. Tanaka's machine-checked
bound is $(1+\delta_d/2)/e$. By the branch $2v_dr_d$ of the minimum in
\cite[eqs.~(3)--(4)]{T},
$\delta_d/2\le v_dr_d$ with $v_d=1/(4e)$ and
$r_d=v_d/(4096de)$. This is smaller than $k_0/(3d^2-2)$ since
$k_0\ge1/(16d)$.

\begin{center}
\begin{tabular}{rrrr}
\toprule
$e$ & Svoray, Theorem C & Theorem~\ref{main} & $y$\\
\midrule
4 & 0.2504020 & 0.2566292 & 0.02651702\\
5 & 0.2001449 & 0.2019527 & 0.00976389\\
6 & 0.1667314 & 0.1669767 & 0.00186037\\
\bottomrule
\end{tabular}
\end{center}
All entries are rounded down. The two middle columns give lower bounds
for $\alpha_e$. The last column gives a lower bound on $\liminf W/c$
as the multiplicity tends to infinity at fixed $e$.

The geometric setup and the first-moment bound below occur in
\cite[Lemma 4.2]{S}. We give a short Brunn--Minkowski proof to retain
the covering parameter. The main refinement concerns Lemma 4.3 of
\cite{S}, which bounds a mean endpoint slack by one sixth of a product
when the larger step is at least twice the smaller one. We obtain a
coefficient tending to $a$ with an explicit additive error. Keeping
the dependence on the defect leads to \eqref{root}.

\section{Two estimates for the same defect}
Set $M=F+m$, $\gamma_j=g_j/M$, $t=\gamma_1$, $\Gamma=\sum_j\gamma_j$.
The Ap\'ery set consists of the least elements of $S$ in the $m$ residue
classes modulo $m$. Its maximum is $M$ since $F$ is the largest gap.
It contains each $g_j$ by minimality, so $\gamma_j\le1$.
For each element take its lexicographically least factorization in the
$g_j$ (no factorization can use $m$). The resulting set $B\subseteq\N^d$
is closed under coordinatewise decrease. Indeed any subword still has
least weight in its residue class, and a lexicographically earlier
factorization would improve the original one by addition.

For uniform $x\in B$, put $X_j=\gamma_j x_j$, $T=\sum_j X_j$ and
$\eta=d-e\E T$. Counting gaps in each residue class gives
$c-L=M\E T-(m-1)/2$, whence
\begin{equation}\label{identity}
 W=M\eta-h(m-1).
\end{equation}
Let $D_j$ be the mean of $1-T$ evaluated at the top of the line through
$x$ parallel to axis $j$ in $B$. On a line of $H+1$ points the top
coordinate is twice the mean coordinate. Consequently
\begin{equation}\label{fiber}
 D_j=(1+\eta)/e-\E X_j,\qquad \sum_j D_j=\eta.
\end{equation}
In particular $0\le D_j\le\eta$.

\begin{lemma}\label{geo}
One has $\eta\ge k-b\Gamma$.
\end{lemma}
\begin{proof}
Let $P=\{z\ge0:\tau(z)=\sum_j z_j\le1\}$.
Scale the union of the half-open cubes $x+[0,1)^d$, $x\in B$, by
the diagonal map with entries $\gamma_j/(1+\Gamma)$.
The result $K$ is a downset in $P$ and a lattice fundamental domain:
before scaling, $B$ represents the cosets of the kernel of
$x\mapsto\sum_jg_jx_j\bmod m$. Thus $P$ covers space by the same
translations. For $q=1-|K|/|P|$, the covering density is $1/(1-q)$.
The bounds $25/18$ and $343/264$ of Fu, Xue and Zong
\cite[Theorems 1.1 and 1.2]{FXZ} give $q\ge q_d$ for $d=3,4$.

For completeness, Svoray's three-translate argument gives $q\ge1/16$
for every $d\ge3$. Translate $K$ by $0,u e_1,u e_2$, where $e_i$
are coordinate vectors and $u=1-(3/4)^{1/d}\in(0,1/2)$. The region covered twice or
more has volume at most $|K|$, since any two of its points share a
translate and are therefore distinct modulo the lattice if distinct.
Replacing $K$ by $P$ adds at most $3q|P|$ to that volume. By pair and
triple intersections the new volume divided by $|P|$ equals
$3(1-u)^d-2(1-2u)^d\ge9/8$. Hence $1+2q\ge9/8$.

Write $U=P\setminus K$ and $V_s=U\cap(1-s)P$ for $0\le s\le1$.
Since $V_s+sP\subseteq U$, Brunn--Minkowski for nonempty $V_s$
(using compact approximation) gives
$|V_s|\le(q^{1/d}-s)_+^d|P|$, also true for empty sections.
Integrating yields $\int_U(1-\tau)\le q^{1+1/d}|P|/e$.
Subtracting from $\int_P(1-\tau)=|P|/e$ gives
$d-e\,\mathrm{mean}_K\tau\ge f_d(q)\ge k$.
The cell means give $\mathrm{mean}_K\tau=(\E T+\Gamma/2)/(1+\Gamma)$.
Rearrangement proves the claim.
\end{proof}
In particular, writing $\sigma=m+\sum_jg_j$, \eqref{identity} gives
$W\ge k(F+\sigma)-h(\sigma-1)$.

\begin{lemma}\label{rem}
For $u,t>0$, real $s$ and integer $N\ge1$, let $\ell=Nt$. Then
\[
 \frac1N\sum_{j=0}^{N-1}((s-jt)\bmod u)
 \ \ge\ (\sqrt2-1)\min(\ell,u)-t/2 ,
\]
where remainders belong to $[0,u)$.
\end{lemma}
\begin{proof}
Write $r(v)=v\bmod u$. The inequality $r(v+w)\le r(v)+w$ for
$w\ge0$ shows that the mean on $[v,v+t)$ is at most $r(v)+t/2$.
The $N$ intervals starting at the sampled arguments form one interval
of length $\ell$. Write $\ell=pu+z$ with $p$ integral and $0\le z<u$.
The integral over it is at least $(pu^2+z^2)/2$, since the residual
interval of length $z$ has smallest integral when it starts at a
multiple of $u$. If $p=0$ the mean is at least $\ell/2$.
Otherwise put $v=z/u$ and $r_0=\sqrt2-1$. Then
$p+v^2-2r_0(p+v)=(v-r_0)^2+(p-1)r_0^2\ge0$,
giving mean at least $r_0u$.
\end{proof}

On a first-coordinate line of $N$ points, the slack at the $j$-top
for $j>1$ is at least $(1-\sum_{i\ne j}X_i)\bmod\gamma_j$:
the top subtracts an integer multiple of $\gamma_j$ and leaves a
nonnegative value. These remainders have the form in Lemma~\ref{rem}.
Since $\ell=Nt\le1+t$ and $\gamma_j\le1$,
$\min(\ell,\gamma_j)\ge\ell\gamma_j/(1+t)$.
Averaging over lines with weights $N/m$ gives $\E\ell=2\E X_1+t$,
and therefore
\[
 D_j\ge \frac{a\gamma_j}{1+t}\E X_1-t/2.
\]
Summing and using \eqref{fiber} yields
\begin{equation}\label{budget}
 \eta+ht\ge D_1+C\left(\frac{1+\eta}{e}-D_1\right),
 \qquad C=\frac{a(\Gamma-t)}{1+t}.
\end{equation}
The parenthesis is nonnegative. Thus for any $0\le A\le\min(1,C)$,
\begin{equation}\label{key}
 \eta+ht\ge A(1+\eta)/e .
\end{equation}

\section{Limits and finite bounds}
\begin{proof}[Proof of Theorem~\ref{main}]
Every word has total degree at most $1/t$, so
$m\le\binom{\lfloor1/t\rfloor+d}{d}$. Hence $t\to0$ as $m\to\infty$.
Since $m/M<t$, we have $M/c\to1$ and $W/c-\eta\to0$ by
\eqref{identity} and boundedness of $\eta$.
Pass to a subsequence with $\eta\to Y=\liminf\eta$ and $\Gamma\to G$,
possible since $\Gamma\le d$. Lemma~\ref{geo} gives $Y+bG\ge k$.
Taking $A=\min(1,C)$ in \eqref{key} gives
$eY/(1+Y)\ge\min(1,aG)$.
If $Y\ge1/d$ we are done. Otherwise the left side is less than one,
so $G\le eY/(a(1+Y))$. Substitution gives $Y\ge y$ by \eqref{root}.
\end{proof}

\begin{corollary}
Let $n$ be a positive integer, $g=1/n$, $z=hg$, and put
\[
 A=\frac{a}{1+g}\left(\frac{k-z}{b}-g\right).
\]
If $0<A\le1$ and $A(1+z)>2ez$, then $W\le0$ implies
$m\le\binom{n-1+d}{d}$.
\end{corollary}
\begin{proof}
Suppose $t\le g$. By \eqref{identity}, $W\le0$ gives
$\eta\le h(m-1)/M<z$. Lemma~\ref{geo} forces
$\Gamma>(k-z)/b$, so $C\ge A$.
Now \eqref{key} implies $(e-A)\eta\ge A-eht\ge A-ez>(e-A)z$,
a contradiction. Thus $t>1/n$ and every word has degree at most $n-1$.
\end{proof}
The following choices satisfy both strict inequalities.
\begin{center}
\begin{tabular}{rrr}
\toprule
$e$ & $n$ & Upper bound on $m$ if $W\le0$\\
\midrule
4 & 77 & $79\,079$\\
5 & 309 & $387\,278\,970$\\
6 & 2152 & $386\,408\,597\,449\,336$\\
\bottomrule
\end{tabular}
\end{center}
For $e=4$ Svoray's Theorem A already rules out negative values.
The table illustrates the finite estimate. It does not resolve the
remaining cases or determine $\alpha_e$ for $e\ge4$.

\paragraph{Verification and assistance.}
The accompanying \texttt{verify.py} encloses radicals by rational
bisection and checks both tables by inequalities. The proof of
Theorem~\ref{main} uses no numerical computation. AI tools assisted
with the mathematics, literature comparison, drafting and code.

\end{document}